\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,graphicx,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={A sharp threshold for palette-preserving hypergraph stepping-up},
 pdfauthor={Mack Grenfell},
 pdfsubject={Lower bounds for hypergraph Ramsey numbers. AI-generated mathematics, code and text. Not peer reviewed.},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-16pt plus -3pt minus -2pt}{6pt}{\large\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lead}[1]{{\bfseries\color{charcoal}#1}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\RR}{\mathrm{R}}\newcommand{\BB}{\mathrm{B}}
\newcommand{\tw}{\operatorname{twr}}
\newcommand{\red}{\textbf{red}}
\newcommand{\blue}{\textbf{blue}}
\newcommand{\Btest}{\textbf{(B)}}
\newcommand{\Rtest}{\textbf{(R)}}
\begin{document}
\thispagestyle{first}
{\fontsize{23}{27}\selectfont\bfseries A sharp threshold for palette-preserving\\hypergraph stepping-up\par}
\vspace{5pt}
{\large Mack Grenfell\hfill{\normalsize 23 December 2026}\par}
\vspace{9pt}
{\small\textbf{Abstract.}
For every $k\ge7$, an arbitrary two-colouring of the $k$-sets of $N$ points avoiding a red $s$-set and a blue $t$-set lifts to a two-colouring of the $(k+1)$-sets of $2^N$ points avoiding a red $(s+1)$-set and a blue $(t+2)$-set, for all $s,t\ge k+1$. The bound $k+1$ is optimal as a common lower threshold on $s$ and $t$. We do not settle the case $t=k$, $s\ge k+1$ in general. Additional colours each cost one. The proof exchanges leaves at the first split of a binary tree where both branches have at least two leaves. For $k\ge14$ we give a formula and a written proof. For $7\le k\le13$ the proof rests on computer-checked tables. This answers the last question in Problem 4 of Lysenstøen \cite{Ly}, whether targets of size $k$ plus a constant suffice for every $k\ge5$. The cases $k=5,6$ are already in \cite{Ly}. We also obtain tower bounds with absolute constants when the target sizes and uniformity grow together.\par
\vspace{4pt}
\textbf{Status.}
AI systems developed the mathematics, code and text under Mack Grenfell's direction. No human has verified the mathematics, and the paper has not been peer reviewed. Two programs check the finite and infinite tree statements. The remaining steps are written proofs, with no full Lean formalisation. Priority is not established. See Section~\ref{sec:scope}.\par}

\section{The transfer}\label{sec:transfer}
For a finite palette $C$ write $N\nrightarrow(s_i)_{i\in C}^{k}$ if some colouring of $\binom{[N]}k$ avoids, for each $i$, a set of $s_i$ points all of whose $k$-subsets have colour $i$. Write $R_k((s_i)_{i\in C})$ for the least $N$ for which avoidance fails. We abbreviate the two-colour number to $R_k(s,t)$, in red, blue order.

\begin{theorem}[computer-assisted]\label{main}
Let $k\ge5$ and fix distinct $\RR,\BB\in C$. Assume $s_i\ge k$ for all $i$, and impose the following additional lower bounds.
\begin{center}\normalfont
\begin{tabular}{lcccl}
\toprule
Input uniformity & $s_{\RR}$ & $s_{\BB}$ & & Status\\
\midrule
$k=5$ & $8$ & $5$ && Known \cite[Theorem B(ii)]{Ly}\\
$k=6$ & $8$ & $7$ && Known \cite[\S9]{Ly}\\
$k\ge7$ & $k+1$ & $k+1$ && This paper\\
\bottomrule
\end{tabular}
\end{center}
From any witness for $N\nrightarrow(s_i)_{i\in C}^{k}$ we construct a witness for
\[
       2^N\nrightarrow(s_i+1+\mathbf1_{i=\BB})_{i\in C}^{k+1}.
\]
In particular, for $k\ge7$ and $s,t\ge k+1$,
\begin{equation}
R_{k+1}(s+1,t+2)>2^{R_k(s,t)-1}. \label{step}
\end{equation}
\end{theorem}

\lead{Sharpness.}
The input with $N=k-1$ and $s=t=k$ is vacuously admissible. Avoiding a red $(k+1)$-set in the output forces every edge blue, giving a blue $(k+2)$-set since $2^{k-1}\ge k+2$. This obstruction, noted in \cite[\S9, Problem 4]{Ly}, proves sharpness of the \emph{common input threshold} for $k\ge7$. The same argument with $N=t-1$ and every input edge blue rules out $s=k$ for every $t\ge k$.

We do not show that the blue threshold is sharp by itself. The case $t=k$, $s\ge k+1$ is outside Theorem~\ref{main}. There the step is known for $s\ge4k-16$ by \cite[Theorem B(iii)]{Ly} with $w=3$, and we do not settle the range $k+1\le s<4k-16$. The possibility of paying only one in both colours at larger thresholds also remains open.

\section{What changes, and the reduction to two tests}\label{sec:reduce}
The stepping-up lemma of Erd\H{o}s and Hajnal turns a colouring of the $k$-sets of $N$ points into one of the $(k+1)$-sets of $2^N$ points. The question is how much the target sizes must grow.

Conlon, Fox and Sudakov \cite[Theorem 4]{CFS} obtain increments $(3,3)$ for every $k\ge4$ and $(2,2)$ at odd $k$. Jartoux, Keller, Smorodinsky and Yuditsky \cite{JKSY} raise all original targets by one while adding colours. We use their caterpillar rule. Lysenstøen \cite{Ly} already obtained increments $(1,2)$ within the palette. For equal inputs the sufficient thresholds in Corollary 3.2 there are $8,8,12,16$ for $k=5,6,7,8$, and $2k$ for $k\ge9$. For first input $k+1$, Theorem D(i) has second threshold $\max(k+1,2^{k-3}-1)$ for $k\ge7$. Remark 6.2 improves the two-colour case at $k=7$ to second threshold 10.

Problem 4 in \cite[\S9]{Ly} concerns the step from targets $(n,n)$ to $(n+1,n+2)$. It asks how far the floor on $n$ can be lowered, and whether $n\ge k+c$ suffices for every $k\ge5$ with some constant $c$. Theorem~\ref{main} answers the second question affirmatively, with $c=3$. For $k\ge7$ the floor $n\ge k+1$ suffices, and this is the least possible. For $k=5,6$ the floor $n\ge8$ is already in \cite{Ly}, and we do not lower it. For instance, $R_9(10,11)>2^{R_8(9,9)-1}$. The gain is the admissible range, including asymmetric and multicolour inputs.

\lead{Split trees.}
Set $m=k+1$. Recursively split any nonempty family of distinct binary strings of length $N$ at its largest nonconstant coordinate, putting zero on the left. Stop at singletons. Restricting to a leaf subset prunes empty branches and suppresses unary nodes, preserving order and the labels of surviving splits. Indeed a split survives exactly when both children are represented. Labels strictly decrease down any path.

A \emph{caterpillar} has a leaf child at every internal node. Its restrictions are caterpillars. On $u+1$ leaves its $u$ internal nodes have distinct labels on a single path. Every choice of $k$ of these labels occurs as the full split set of an $m$-leaf restriction. Follow the path to a terminal leaf, keeping that leaf and the side leaf at every chosen split. At the last pair fix either child as the continuation.

\lead{Rank and gap.}
The rank $\rho(T)$ is the largest size of a caterpillar restriction, and $g(T)=|T|-\rho(T)$, counting leaves. A leaf has rank one. If the children are $A,B$, then
\[
 \rho(T)=1+\max(\rho(A),\rho(B)),\qquad
 g(T)=\min\{|A|-1+g(B),\, |B|-1+g(A)\}.
\]
A caterpillar crossing the split uses a singleton on at least one side, and a largest caterpillar on the other side suffices. Deleting a leaf reduces rank by at most one, so gap cannot increase.

Every noncaterpillar contains a four-leaf witness with two leaves on either side of a split. Every tree of gap at least two has a six-leaf witness of gap at least two. Strip initial singleton splits, which preserve gap. At the first split with both sides of size at least two, take three leaves on each side if possible. Otherwise one side is a pair and the other has positive gap by the formula. Keep that pair and a four-leaf witness opposite it. Both six-leaf shapes have rank four. These facts also appear in \cite[\S4]{Ly}.

\section{The certificate and the colouring}
We colour each caterpillar on $m$ leaves by the input colour on its $k$ split labels. On all other $m$-leaf trees the rule uses just red and blue, ignoring labels. Set
\[
 (b,d)=
 \begin{cases}
 (3,1)&m=6,\\
 (2,2)&m=7,\\
 (1,2)&m\ge8 .
 \end{cases}
\]
The required tests concern \emph{ordered full binary trees}. A witness in either test must itself be a noncaterpillar.

\Btest\quad Every noncaterpillar on $m+b$ leaves has a \blue\ $m$-leaf restriction.

\Rtest\quad Every tree on $m+d$ leaves of gap at least two has a \red\ $m$-leaf restriction.

\lead{Why the tests suffice.}
The table in Theorem~\ref{main} says precisely $s_{\RR}+1\ge m+b$ and $s_{\BB}+2\ge m+d$. A red target must be a caterpillar. Otherwise extend its four-leaf witness to $m+b$ leaves within the target and apply \Btest. A blue target has gap at most one, by extending the six-leaf witness to $m+d$ leaves and applying \Rtest. A target in another colour must be a caterpillar since every noncaterpillar of size at least $m$ contains a noncaterpillar of size $m$.

Thus each hypothetical target in colour $i$ contains a caterpillar on $s_i+1$ leaves. All $k$-subsets of its $s_i$ labels have colour $i$ in the input, a contradiction. The output has $2^N$ vertices. Taking $N=R_k(s,t)-1$ gives \eqref{step}.

\lead{The rule for $m\ge15$.}
In a noncaterpillar remove the initial $r$ singleton splits, called the stem. What remains is the \emph{core}, with $h$ leaves and a first fork whose two children have at least two leaves each. A tree is \emph{marked} if it is a noncaterpillar and
\[
                      h=4 \quad\text{or}\quad r\in\{1,4\}.
\]
The mark of a child is always evaluated within that child. Let $i$ be the number of leaves on the \emph{left} of the first fork. The following sets list the red choices before one exception.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Stem & Odd $m$ & Even $m$\\
\midrule
$0$ & $I_m=\{3,5,8,10,\ldots,m-3\}$ & $I_m=\{3,5,8,11,\ldots,m-3\}$\\
$1$ & $J_m=\{2,4,6,\ldots,m-3\}$ & $J_m=\{2,4,6,7,9,\ldots,m-3\}$\\
$\ge2$ & $S_m=\{3,6,8,\ldots,m-5\}$ & $S_m=\{3,5,7,\ldots,m-5\}$\\
\bottomrule
\end{tabular}
\end{center}
Each row ends with the indicated arithmetic progression of step two. For $r=0,1$, use red exactly for $i\in I_m,J_m$, respectively, then \textbf{reverse} the colour if a child has size two or three and the other is marked. For $r\ge2$, simply use red exactly for $r\in S_m$. All remaining choices are blue.

\section{Exchanging a leaf at the first fork}\label{sec:exchange}
The reason for the two short-stem rows is that we sometimes have a choice. We may keep a whole core, or put a singleton above the core and delete one leaf inside it. We arrange that these options always supply both colours.

\begin{lemma}[changing a mark]\label{mark}
From any tree on at least eleven leaves one can delete one leaf to obtain an unmarked tree. From a marked tree of that size one can also delete one leaf to retain the mark.
\end{lemma}
\emph{Proof.} Any deletion works for a caterpillar. If $h=4$, deleting in the core gives a caterpillar and deleting on the stem keeps the mark. If $r=1$ or $4$ and $h\ge5$, deleting a stem leaf removes the mark. Trimming a fork child of size at least three preserves the fork and the mark. In the remaining unmarked cases with $h\ge6$, trim the fork the same way to keep $h\ge5$. If $h=5$, there are at least six stem leaves, so deleting one leaves the tree unmarked.\qed

\begin{lemma}[exchange]\label{exchange}
Let $m\ge15$ and let $C$ be an $m$-leaf tree with a fork at the root. Consider $C$ and all trees obtained by deleting a leaf while keeping both fork children of size at least two, then adjoining one singleton above the fork on either fixed side. Both colours occur.
\end{lemma}
\begin{figure}[ht]
\centering
\includegraphics{exchange.pdf}
\caption{The exchange at $m=16$. On the left, keep the whole fork and omit the singleton above it. On the right, keep the singleton and delete one leaf from the right child. Since $5\in I_{16}$ and $5\notin J_{16}$, the colours differ. Triangles denote arbitrary subtrees of the indicated sizes.}
\label{fig:exchange}
\end{figure}

\emph{Proof.} When the smaller side has size two or three, delete from the opposite side preserving its mark status by Lemma 2. For either orientation, the zero-stem row gives blue at two and red at three before reversal. The one-stem row gives the opposite, and the reversal condition is unchanged. For smaller size four keep it unchanged. The two rows give blue and red without reversal.

If both sides have at least five leaves, the available bits are
\[
 \mathbf1_{I_m}(i),\qquad \mathbf1_{J_m}(i-1),\qquad \mathbf1_{J_m}(i).
\]
For odd $m$ the last two differ by parity. For even $m$ the only consecutive equal bits in $J_m$ in this range are the ones at $6,7$, and $7\notin I_m$. Thus the three are never all equal.\qed

\section{Proof of the two tests in the infinite range}\label{sec:infinite}
A core of size $h$ may be trimmed to any size from $4$ to $h$ while retaining its fork. Retain at least two leaves per child and distribute the rest arbitrarily. We may independently retain any number of stem leaves.

\lead{\Btest\ One deletion from $m+1$ leaves.}
Let the tree be a noncaterpillar. With one stem leaf, Lemma~\ref{exchange} applies directly. With at least two, if $h=4$ delete a stem leaf, leaving $m-4\notin S_m$ stem leaves. Otherwise trim the core if $r\notin S_m$. If $r\in S_m$, delete a stem leaf, since $r-1\ge2$ and consecutive counts never both lie in $S_m$.

Suppose there is no stem. For smaller side two, delete opposite it to obtain an unmarked child. For smaller side three, if the opposite child is unmarked, shrink the three to two. If marked, shrink that opposite child keeping its mark. In either case the result is blue. For both sides of size at least four, one of the two consecutive possible left sizes is outside $I_m$. This choice cannot leave either side of size three, since $3,m-3\in I_m$. There is no reversal. This proves \Btest.

\lead{\Rtest\ Two deletions from $m+2$ leaves.}
Assume gap at least two. The core then has at least six leaves. For one or two stem leaves trim the core to $m$ leaves. Lemma~\ref{exchange} applies since we can keep zero or one stem leaf. For $r\ge3$ we have $r\le m-4$. The set $S_m$ starts at three, ends at $m-5$, and has gaps at most three. Choose $q\in S_m\cap[r-2,r]$. Keep $q$ stem leaves and trim the core to $m-q$ leaves.

Now take a fork at the root. For smaller side three or four, keep three and choose an unmarked $(m-3)$-leaf restriction on the other side, using Lemma~\ref{mark} for the last deletion. If both sizes are at least five, with left size $a$, choose a left count in
\[
                  [a-2,a]\cap [5,m-5]\cap I_m .
\]
This is possible because $5,m-5\in I_m$ and successive entries differ by at most three. No reversal applies.

\lead{The pair case.}
Suppose the smaller side consists of a pair. Its opposite tree $T$ on $m$ leaves is a noncaterpillar by the gap formula. If marked, trim $T$ twice preserving its mark. The retained pair now gives red by reversal. If $T$ is unmarked with no stem, apply Lemma~\ref{exchange} to $T$, retaining zero or one leaf from the pair.

Otherwise $T$ has $2\le t\le m-5$ stem leaves and $t\ne4$. If $t\in S_m$ discard the pair. If not, then $t+1\in S_m$. Indeed the only two successive omissions in $[2,m-5]$ are $4,5$ for odd $m$. Keep one leaf of the pair as an extra singleton and trim one leaf from the core of $T$, preserving the fork. This gives red and proves \Rtest.\qed

\lead{Why mark four stem leaves?}
Without this exception, for odd $m$ take a pair opposite a tree with four stem leaves and fork sizes $4,m-8$. Discarding the pair or retaining just one of it leaves four or five stem leaves, both blue. Retaining the pair leaves the opposite tree with at least two stem leaves and core size at least $m-6$, which is unmarked if four stem leaves are not a mark. Every choice would be blue. The extra mark makes the last option red when we trim inside the core.

\section{Finite colourings and their verification}
For $6\le m\le14$ the certificates in \texttt{cert/finite.json} give the red noncaterpillars. All other noncaterpillars are blue. A leaf is encoded by $0$, a fork or singleton split by $1$ followed by the two child codes. In unordered rows put the lexicographically smaller code first at each split. Such a rule induces a rule on ordered trees by forgetting order, which commutes with restriction.

\begin{center}
\begin{tabular}{rlrrrr}
\toprule
$m$ & Convention & All shapes & Red & \Btest\ tests & \Rtest\ tests\\
\midrule
6 & unordered & 6 & 2 & 45 & 6\\
7 & unordered & 11 & 6 & 45 & 39\\
8 & ordered & 429 & 157 & 1,302 & 3,774\\
9 & unordered & 46 & 20 & 97 & 198\\
10 & unordered & 98 & 50 & 206 & 441\\
11 & ordered & 16,796 & 7,609 & 57,762 & 196,236\\
12 & unordered & 451 & 243 & 982 & 2,167\\
13 & unordered & 983 & 535 & 2,178 & 4,837\\
14 & unordered & 2,179 & 1,195 & 4,849 & 10,891\\
\bottomrule
\end{tabular}
\end{center}
{\small The third column counts $m$-leaf trees, including caterpillars. The last two columns count source trees satisfying the respective gap hypothesis, at sizes $m+b$ and $m+d$.\par}

\lead{Computer-verified.}
We used a Boolean variable for each noncaterpillar shape. Each source tree contributes a clause requiring some eligible restriction to have the indicated colour. CaDiCaL found assignments. No negative solver result is used. Both checkers read the assignments without invoking a solver.

\texttt{first.py} recursively pairs all smaller trees. It evaluates rank by the recurrence in Section~\ref{sec:reduce} and iterates all single-leaf deletions. Such a deletion is either inside one child or removes a singleton child and suppresses its parent. Thus iteration produces exactly the required restrictions.

\texttt{second.py} proceeds upwards, inserting a leaf beside an arbitrary rooted subtree, including the whole tree, in either orientation. This inverts deletion. Starting with the blue list, expand $b$ times and add all caterpillars. Starting with the red list, expand $d$ times and add all one-leaf extensions of caterpillars. The added trees are precisely the respective exceptions. Both unions have the full tree count, computed by Catalan numbers or by counting unordered child pairs with repetition. This proves both tests in the finite range and completes Theorem 1.\qed

\section{How the infinite rule was checked}\label{sec:infinite-check}
The proof in Sections~\ref{sec:exchange} and~\ref{sec:infinite} covers every $m\ge15$ without computation. As a cross-check we also verified the infinite family by two finite procedures. The file \texttt{cert/symbolic.json} records the exceptional counts and the starts of the rows. From the formal seeds at $13$ and $16$, replace $m$ by $m+2$ by appending the old $m-1$ to both $I_m$ and $J_m$. The seed at 13 only initialises the odd progression. Both checkers validate these data and evaluate the equivalent parity formulas.

\lead{First check, closure under joining trees.}
The state $\sigma(T)$ retains size exactly below 17 and parity from 17 onwards, gap capped at two, stem length exactly below six and parity thereafter, and a flag for core size four. At a fork it stores the bits for that fork at zero and one stem leaf. The latter uses the parity of the core size plus one. Above the first singleton only that latter bit is needed, and above two neither is needed. The colour at two or more stems uses just parity, the small counts and the four-leaf flag. A caterpillar returns neither colour.

These fields suffice to compute the parent state from its children. The gap recurrence only needs values through two. At a fork, large left sizes enter the two rows only by parity, and the mark is read from the opposite child. Joining with the empty tree returns the other child. Tests are applied only at their prescribed sizes, so auxiliary colour bits below size 15 have no independent significance.

Starting with a single leaf, the program forms all ordered joins of the profiles
\[
 \left(\sigma(T),\ \{\sigma(T-X):|X|=1\},\ \{\sigma(T-X):|X|=2\}\right),
\]
where $X$ ranges over leaves and $T-X$ means restriction. For two deletions the allocations to the children are $(2,0),(1,1),(0,2)$. If both children have size at least six, both retain size at least four. Then only their sizes matter at the join. The checker groups these pairs by their sets of clipped sizes at each deletion count and verifies the projection on every encountered basic state pair. Closure gives 4,424 profiles. Induction on trees proves exhaustiveness. The one-deletion test starts at size 16 and the two-deletion test at size 17.

\lead{Second check, binary arithmetic.}
The other program represents the legal moves of Sections~\ref{sec:exchange} and~\ref{sec:infinite} by eleven implications involving affine inequalities and parity in two nonnegative integers. It treats both orientations and both possible marks. Reading low binary digits $d,e$ in $au+bv+c\ge0$ replaces $c$ by $\lfloor(c+ad+be)/2\rfloor$ on the remaining digits. Parity is fixed by the first digits. Breadth-first closure of these bounded carries checks every stopping state, 2,252 states summed over the implications. Appendix~\ref{app:moves} explains why each encoded move is available.

\lead{Negative controls.}
Both programs reject the variant without the four-stem mark. Both also reject a version with no red noncaterpillars in any one of the nine finite rows. These tests are reproduced by \texttt{cert/stress.py}.

\section{Iteration with a fixed palette}\label{sec:iterate}
Put $E_0(x)=x$, $E_{j+1}(x)=2^{E_j(x)}$, and $\tw_h(x)=E_{h-1}(x)$. Write $R_k^{(q)}(s)$ for the $q$-colour diagonal number.

\begin{corollary}\label{iterate}
Let $j\ge7$, $d\ge0$ and $q\ge2$. For $q$ sizes $s_i\ge j+1$ and nonnegative integers $e_i$ with $\sum e_i=d$,
\[
 R_{j+d}\big((s_i+d+e_i)_{i=1}^q\big)
        > E_d\big(R_j((s_i)_{i=1}^q)-1\big).
\]
In particular, for every $n\ge j+1$,
\[
 R_{j+d}^{(q)}(n+d+\lceil d/q\rceil)>E_d\big(R_j^{(q)}(n)-1\big).
\]
\end{corollary}
\emph{Proof.} At each step name one colour blue and any different colour red. Name colour $i$ blue exactly $e_i$ times. Each threshold grows by at least one, so the hypotheses persist. The ground set grows by exponentiation at each step. Balance the $e_i$ for the diagonal statement and enlarge targets as needed.\qed

The same iteration in \cite[Corollary 7.3]{Ly} requires $n\ge 2j+d-1$. Here $n$ need not depend on the number of steps. For example $R_k(k+1,2k-6)>E_{k-7}(R_7(8,8)-1)$. Earlier results of Pudlák, Rödl and Wesley \cite{PRW} already give high towers even at $(k+1,k+2)$. The point is to retain the \emph{arbitrary input} and its quantitative dependence on the sizes.

\begin{corollary}\label{tower}
There are absolute $c>0$ and $x_0$ such that for all integers $k\ge7$ and $x\ge x_0$, writing $z=x+\lceil3(k-7)/2\rceil$, we have
\begin{align*}
 R_k(k+1,2k+x)&>\tw_{k-1}(c x^{1/5}),\\
 R_k(k+2,2k+x)&>\tw_{k-1}(c x),\\
 R_k(z,z)&>\tw_{k-1}(c x^2).
\end{align*}
\end{corollary}
\emph{Proof.} Use the three initial pairs $(8,x+14),(9,x+14),(x,x)$ at uniformity seven. We need their Ramsey numbers minus one to be at least $E_5$ of the respective arguments. For the first, Fan, Li, Lin and Ning \cite[Theorem 1.4]{Fan} give $R_4(5,t)\ge E_2(c_0 t^{1/5})$ for large $t$. A lemma of Mubayi and Suk \cite[Lemma 2.1]{MS} states that for $\ell\ge5$ and $n\ge p\ge\ell+1$,
\begin{equation}
 R_\ell(p,2\ell n)>2^{R_{\ell-1}(p-1,n)-1}. \label{ms}
\end{equation}
Apply it at output uniformities $\ell=5,6,7$ with $p=6,7,8$ and $n=t,10t,120t$. The hypotheses hold once $t\ge6$. The second size is multiplied by $10,12,14$ in turn, so take $t=\lfloor (x+14)/1680\rfloor$.

For the second pair, use Du, Hu, Liu and Wang \cite[Corollary 1.3]{Du} at the single fixed uniformity seven. For the third, a fair random colouring of triples on $M=2^{\lfloor u^2/12\rfloor}$ points has expected monochromatic count $2\binom{M}{u}2^{-\binom u3}<1$ for large $u$. Four applications of the Erd\H{o}s--Hajnal lemma, as stated in \cite[Theorem 1]{CFS}, give $E_4(M)$ points at target $16u-4$. Take $u=\lfloor(x+4)/16\rfloor$.

The cited stepping inequalities take $R-1$ to at least $2^{R-1}$ for the new number minus one. At any initial estimate we may decrease the absolute constant to absorb a subtraction of one, since $E_h(2y)-E_h(y)>1$ for $y$ sufficiently large. Now apply Corollary~\ref{iterate} with $d=k-7$, putting all extra increments on blue in the first two cases and balancing them in the last. Since $E_d\circ E_5=\tw_{k-1}$, the constants are uniform in $k$.\qed

\section{A bound in terms of the sum of the targets}\label{sec:sum}
\begin{corollary}\label{joint}
For $k\ge7$ and $3\le a\le b$ put
\[
                  D=a+b-k,\qquad H=\min(a,D).
\]
For all sufficiently large $D$, with absolute constants throughout,
\[
       R_k(k+a,k+b)>\tw_{k-1}\big(cHD\log(1+D/H)\big).
\]
Thus the sum of the two targets can be as small as $3k+D$. All logarithms here are base two.
\end{corollary}
\emph{Proof.} Take $u=\min(a,\lfloor(D+7)/2\rfloor)$ and $v=D+7-u$. Then $u\le a$, $v\le b$. Indeed when $u=a$ we have $v=b-(k-7)$, and otherwise $b\ge\lceil(D+7)/2\rceil$. Apply Corollary~\ref{iterate} to $(7+u,7+v)$ with extra increments $a-u,b-v$. Their sum is $k-7$. We have $u\asymp H$ and $v\asymp D$. If $v/u$ is bounded by a sufficiently large absolute cutoff, the diagonal estimate at uniformity seven from Corollary~\ref{tower} suffices by monotonicity.

Above that cutoff put $s=\lfloor(u+5)/2\rfloor\ge4$ and $t=\lfloor(7+v)/3360\rfloor$. Conlon, Fox and Sudakov \cite[Theorem 1.3]{Triple} give $\log R_3(s,t)\ge c_1st\log(t/s)$ for $4\le s\le c_2 t$. Choose the cutoff so this holds and $t/s\ge (v/u)^{1/2}$, possible since $t/s\gg v/u$. The classical off-diagonal step \cite[before Theorem 4]{CFS} gives $(2s-1,2t-1)$ at uniformity four. Three applications of \eqref{ms}, with $\ell=5,6,7$, $p=2s,2s+1,2s+2$ and $n=2t-1,10(2t-1),120(2t-1)$, give $(2s+2,1680(2t-1))$, within the desired initial sizes. The hypothesis $p\ge\ell+1$ holds since $s\ge4$, and $n\ge p$ holds since the ratio cutoff makes $t>s$. This gives the required seven-uniform estimate since $st\log(t/s)\gg HD\log(1+D/H)$.\qed

\section{Scope, reproducibility and disclosure}\label{sec:scope}
\lead{What is checked.}
The mathematical proof reduces Theorem~\ref{main} to \Btest\ and \Rtest. Both are computer-verified for every claimed uniformity. The two checkers are \texttt{cert/first.py} and \texttt{cert/second.py}. They use different methods and share no code. A third program, \texttt{cert/third.py}, repeats the finite range by direct enumeration. All need only Python 3.10 or later and the supplied JSON files. The file \texttt{cert/lift.py} evaluates the colouring on a single edge. The program \texttt{cert/discover.py} regenerates finite assignments using CaDiCaL. Alternative satisfying assignments are equally valid. The files are at \mbox{\href{https://github.com/macklpgr/hypergraph-stepping-up}{\texttt{github.com/macklpgr/hypergraph-stepping-up}}}.

The reduction to trees, the translation back to Ramsey numbers and the deductions from other papers are mathematical arguments outside the machine checks. There is no full Lean formalisation. The estimates used as inputs in Sections~\ref{sec:iterate} and~\ref{sec:sum} are credited to the cited works. Their statements were compared with the sources, and their proofs were not checked here.

\lead{Limits.}
This does not settle the two-colour step with both increments one, the optimal thresholds at $k=5,6$, the case $t=k$, $k+1\le s<4k-16$ for $k\ge7$, or the growth of $R_k(k+1,k+1)$. What appears to be new is the arbitrary-input range in Theorem~\ref{main} for $k\ge7$. We found no equivalent earlier result in a literature search through 23 December 2026. That search cannot establish priority, and none is claimed.

\lead{AI disclosure.}
AI systems developed the mathematics, code and text under Mack Grenfell's direction. OpenAI Codex and its subagents produced the argument, the search, the checkers and the manuscript. Claude Opus 5.6 prepared this version for release and rechecked the citations. A separate AI reviewer checked the proof and the finite tables with independently written code, which is not included here, and found no error in Theorem~\ref{main}. That is not peer review. No human has verified the mathematics, and the paper has not been peer reviewed.

\appendix
\section{The moves encoded in the second check}\label{app:moves}
This appendix supports the cross-check in Section~\ref{sec:infinite-check}. The proof of Theorem~\ref{main} does not use it. Each implication has two unknown nonnegative integers. They are the numbers $r,h$ of stem and core leaves, or the sizes $a\le b$ of the children at the first fork. The target size $m$ is their sum plus a fixed integer, so there is no upper bound on $m$.

\lead{Marks.}
Two implications cover all $r+h\ge11$ with $h\ge4$. The first says that a marked tree has a deletion that stays marked, the second that any noncaterpillar has a deletion that is unmarked. The moves are deleting a stem leaf, and deleting a core leaf while keeping the fork when $h\ge5$. When $h=4$ a core deletion gives a caterpillar, which is unmarked.

\lead{Few stem leaves.}
The program treats both orientations and both possible marks of the larger child. It keeps zero or one stem leaf and leaves child sizes $x\ge2$ and $y\ge4$, where $x$ comes from the smaller child. If $x\ge4$ there is no reversal. If $x\in\{2,3\}$ the colour is reversed exactly when the retained larger child is marked. If $j>0$ leaves were deleted from that child, the program relies on the two mark implications only when $b\ge10+j$, so that the last deletion starts from at least eleven leaves. It may then ask for an unmarked result, or for a marked one if the child was marked at the start. If $j=0$ it uses the original mark.

\lead{Many stem leaves.}
The program tries every number of stem deletions that leaves at least two stem leaves and four core leaves. For \Rtest\ it assumes $h\ge6$, since a tree with $h\le5$ has gap at most one.

\lead{A pair at the root in \Rtest.}
The opposite tree $T$ is a noncaterpillar. If $T$ is marked, the program keeps the pair and deletes twice in $T$. If $T$ has no stem, keeping zero or one leaf of the pair has the same effect as keeping zero or one of two stem leaves above the fork of $T$, because the rule ignores the direction of a stem split. This is the two-stem implication. If $T$ is unmarked with $t\ge1$ stem leaves, the program either discards the pair, leaving $t$ stem leaves, or keeps one leaf of it and trims one core leaf, leaving $t+1$.

\begin{center}\small
\begin{tabular}{lr@{\qquad\quad}lr}
\toprule
Implication & States & Implication & States\\
\midrule
Marked to marked & 55 & \Rtest, one stem leaf & 290\\
Any noncaterpillar to unmarked & 55 & \Rtest, two, or pair and no stem in $T$ & 255\\
\Btest, no stem & 290 & \Rtest, at least three stem leaves & 154\\
\Btest, one stem leaf & 255 & \Rtest, pair and $T$ marked & 327\\
\Btest, at least two stem leaves & 129 & \Rtest, pair and $T$ unmarked with a stem & 115\\
\Rtest, no stem, sides at least three & 327 & Total & 2,252\\
\bottomrule
\end{tabular}
\end{center}

\lead{Why the search is exhaustive.}
Every implication is a Boolean combination of inequalities $\alpha u+\beta v+c\ge0$ and parity conditions on such forms. Write $u=2u'+d$ and $v=2v'+e$ with $d,e\in\{0,1\}$. The inequality becomes
\[
 \alpha u'+\beta v'+\Big\lfloor\frac{c+\alpha d+\beta e}2\Big\rfloor\ge0 .
\]
The new offset is at most $\max(|c|,|\alpha|+|\beta|)$ in absolute value, so only finitely many offsets occur. The first pair of digits fixes every parity. A state consists of all offsets and parities. Setting the unread parts to zero gives the truth values for the pair of integers read so far, and equal states behave identically on every continuation. Visiting each reachable state once therefore tests every pair of nonnegative integers.

\end{document}